\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{135B62}
\definecolor{warm}{HTML}{B4531A}
\usepackage[colorlinks,allcolors=ink,pdftitle={Counterexamples to the strong stress-flex conjecture},pdfauthor={Fabien Stepho}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\head}[1]{\medskip\noindent\textbf{#1.}\enspace}
\title{Counterexamples to the strong stress-flex conjecture}
\author{Fabien Stepho\\[2pt]\normalsize Independent researcher, France\\
 \small\url{https://orcid.org/0009-0006-6271-2275}}
\date{\normalsize 28 December 2026 \textperiodcentered{} \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\begin{abstract}
Take the edges of a convex $d$-polytope as bars and join every vertex to a
cone point by further bars. The strong stress-flex conjecture of Connelly,
Gortler, Theran and Winter predicts that every equilibrium stress is
orthogonal, at the cone point, to every infinitesimal flex. For interior cone
points we prove this in dimension three and give counterexamples in every
dimension $d\ge4$. The first is a bipyramid over a triangular prism, in which
only one triangle moves. These examples have $d+4$ vertices, the smallest
possible number. Orthogonality holds whenever the stress or the flex extends
continuously to all nearby cone points. Hence each
polytope satisfies the conjecture at almost every cone point. The same criterion
recovers the result of Pachyli, Prosanov and Winter for the Wachspress stress. In dimension three the conjecture fails for some exterior cone points
and, in its version for closed surfaces, for some embedded tori.
\end{abstract}

\section{Introduction}

Let $P\subset\R^d$ be a convex polytope with vertices $p_1,\dots,p_n$, and let
$o\in\R^d$ be any point, the \emph{cone point}. Throughout, polytopes in
$\R^d$ have dimension $d$. Place a bar on every
edge of $P$ and join every vertex to $o$ by another bar. When $o$ lies in the
interior of $P$, this \emph{coned polytope framework} is rigid
\cite[Theorem~4.5]{Winter24} and even prestress stable
\cite[Theorem~1.1]{PPW}.

To first order, the framework is governed by two systems of linear equations.
Let $E$ be the set of edges of $P$. An \emph{infinitesimal flex}, or flex for
short, assigns to every vertex a velocity $v_i\in\R^d$ such that
\begin{equation}\label{flex}
 (p_i-o)\cdot v_i=0,\qquad
 (p_j-p_i)\cdot(v_j-v_i)=0\quad(ij\in E).
\end{equation}
The cone point is at rest here. This is no restriction, since its velocity can
be subtracted from all others. An \emph{equilibrium stress} assigns a real
number $\omega_{ij}=\omega_{ji}$ to every edge and a real number $a_i$ to every
cone bar such that
\begin{equation}\label{balance}
 \sum_{j:\,ij\in E}\omega_{ij}(p_j-p_i)=a_i(p_i-o)
 \qquad\text{for every }i .
\end{equation}
Adding these equations gives $\sum_i a_i(p_i-o)=0$, the balance of forces at
the cone point. The stress-flex conjectures ask whether the velocities satisfy
the same relation as the positions,
\begin{equation}\label{orth}
 \sum_i a_i v_i=0 .
\end{equation}
If \eqref{orth} holds we say, following \cite{PPW}, that the stress is
\emph{orthogonal} to the flex. In general we call $\sum_i a_iv_i$ the
\emph{defect}. It vanishes for the trivial flexes $v_i=S(p_i-o)$ with $S$
skew-symmetric.

Connelly, Gortler, Theran and Winter proposed two conjectures \cite{CGTW}.
The weak one concerns a single distinguished stress, the Wachspress or
Izmestiev stress \cite{Izmestiev,Winter24}, and an interior cone point. It
implies prestress stability in the sense of \cite{CW96} and was proved by
Pachyli, Prosanov and Winter \cite[Theorem~1.2]{PPW}. The strong one
\cite[Conjecture~5.2]{CGTW} asserts \eqref{orth} for every stress, every flex
and every position of the cone point. It is restated for closed polyhedral
surfaces in \cite[Conjecture~6.1]{PPW}, where the case of arbitrary stresses is
left open even for convex polytopes \cite[Section~6.2]{PPW}. The bars of a
surface are the sides of its polygonal faces, without diagonals, as in
\cite[Figure~1]{PPW}.

For interior cone points the answer depends on the dimension.

\begin{theorem}\label{main}
\textup{(a)} For every convex polytope in $\R^2$ or $\R^3$ and every interior
cone point, every stress is orthogonal to every flex.

\textup{(b)} For every $d\ge4$ there are a convex $d$-polytope with $d+4$
vertices and an interior cone point for which some stress is not orthogonal to
some flex.
\end{theorem}

\begin{theorem}\label{minimum}
Let $d\ge4$. For every convex $d$-polytope with at most $d+3$ vertices and
every interior cone point, every stress is orthogonal to every flex.
\end{theorem}

Thus $d+4$ is the smallest possible number of vertices in
Theorem~\ref{main}(b). In dimension four the example is a bipyramid over a
triangular prism (Figure~\ref{figmain} and Section~\ref{example}). One triangle of the
prism twists and all other vertices are at rest. Without the poles, the prism in $\R^3$
coned from the same point has the same flex, but only one stress up to a factor, the
Wachspress stress \cite[Section~6.2]{PPW}, and the two are orthogonal. The poles allow a stress
with cone weights $-2$, $2$ and $0$ at the three vertices of the turning triangle. These
vertices have different velocities, so the two nonzero terms of \eqref{orth} do not cancel. Prestress stability is not
affected, since it rests on the Wachspress stress alone.

\begin{figure}[t]
\centering
\newcommand{\project}[5]{\coordinate (#1) at
 ({#2*0.95-#3*0.10+#5*2.75},{-#2*0.26+#3*0.42+#4*1.12});}
\newcommand{\joints}{\useasboundingbox (-3.2,-1.8) rectangle (3.2,1.95);
 \project{a1}{1}{0}{1}{0}\project{a2}{0}{1}{1}{0}\project{a3}{-1}{-1}{1}{0}
 \project{c1}{1}{0}{-1}{0}\project{c2}{0}{1}{-1}{0}\project{c3}{-1}{-1}{-1}{0}
 \project{yp}{0}{0}{0.5}{1}\project{ym}{0}{0}{0.5}{-1}\project{o}{0}{0}{0.5}{0}}
\begin{tikzpicture}[scale=1.08,line join=round,line cap=round,font=\small]
 \joints
 \foreach \p in {yp,ym}\foreach \x in {a1,a2,a3,c1,c2,c3}
  \draw[black!28,line width=.35pt] (\p)--(\x);
 \draw[black!60,line width=.6pt] (c1)--(c2)--(c3)--cycle;
 \foreach \i in {1,2,3}\draw[black!60,line width=.6pt] (a\i)--(c\i);
 \fill[warm,opacity=.13] (a1)--(a2)--(a3)--cycle;
 \draw[warm,line width=1pt] (a1)--(a2)--(a3)--cycle;
 \begin{scope}[warm,line width=.9pt,-{Stealth[length=5pt]}]
  \draw (a1)--++({-0.10*0.85},{0.42*0.85});
  \draw (a2)--++({-0.95*0.6},{0.26*0.6});
  \draw (a3)--++({1.05*0.6},{-0.68*0.6});
 \end{scope}
 \foreach \x in {a1,a2,a3}\fill[warm] (\x) circle (1.5pt);
 \foreach \x in {c1,c2,c3,yp,ym}\fill[black!75] (\x) circle (1.5pt);
 \fill[ink] (o) circle (1.9pt);
 \node[right=2pt] at (yp) {$y_+$};\node[left=2pt] at (ym) {$y_-$};
 \node[below=2pt,ink] at (o) {$o$};
 \node[below right=-1pt,warm] at (a1) {$x_{1+}$};
 \node[above right=-1pt,warm] at (a2) {$x_{2+}$};
 \node[above left=-1pt,warm] at (a3) {$x_{3+}$};
\end{tikzpicture}\hfill
\begin{tikzpicture}[scale=1.08,line join=round,line cap=round,font=\small]
 \joints
 \draw[black!22,line width=.5pt] (a1)--(a2)--(a3)--cycle (c1)--(c2)--(c3)--cycle
  (a1)--(c1) (a2)--(c2) (a3)--(c3);
 \foreach \x in {a1,c2}{
  \draw[ink,line width=.7pt] (yp)--(\x)--(ym);
  \draw[warm,line width=1.5pt,dash pattern=on 4pt off 3pt] (o)--(\x);}
 \foreach \x in {a2,c1}{
  \draw[warm,line width=.7pt,dash pattern=on 3pt off 2.4pt] (yp)--(\x)--(ym);
  \draw[ink,line width=1.5pt] (o)--(\x);}
 \foreach \x in {a3,c3}\fill[black!35] (\x) circle (1.3pt);
 \foreach \x in {a1,a2,c1,c2,yp,ym}\fill[black!80] (\x) circle (1.6pt);
 \fill[ink] (o) circle (1.9pt);
 \node[right=2pt] at (yp) {$y_+$};\node[left=2pt] at (ym) {$y_-$};
 \node[below left=-1pt,ink] at (o) {$o$};
 \node[below right=-1pt] at (a1) {$x_{1+}$};
 \node[above=1pt] at (a2) {$x_{2+}$};
 \node[below=1pt] at (c1) {$x_{1-}$};
 \node[above left=5pt,xshift=5pt] at (c2) {$x_{2-}$};
\end{tikzpicture}
\caption{A convex polytope in $\R^4$ with eight vertices for which the strong
conjecture fails. The poles $y_\pm$ lie on either side of the hyperplane that
contains the prism, and the cone point $o$ is their midpoint. Left: the flex. Only the upper triangle moves (cone bars not
drawn). Right: the stress. Solid teal bars have positive and dashed orange bars negative weight, $\pm1$ on the thin bars and $\pm2$ on the thick cone bars. Grey bars carry
no weight. Coordinates are given in Section~\ref{eight}, and arrows are not to
scale.}
\label{figmain}
\end{figure}

Orthogonality holds if, in each direction, the stress or the flex can follow the cone
point.

\begin{theorem}\label{principle}
Consider any framework with joints $p_1,\dots,p_n\in\R^d$, coned from $o$. Let
$(\omega,a)$ be a stress and $v$ a flex. Then $\sum_i a_iv_i=0$ if for every line
through $o$ one of the following holds:
\begin{enumerate}
\item[\textup{(i)}] $a$ is a limit of cone weights of stresses for cone points on this
line other than $o$;
\item[\textup{(ii)}] $v$ is a limit of flexes for cone points on this line other than
$o$.
\end{enumerate}
\end{theorem}

The reason is that forces in equilibrium do no work. Let a stress for the cone point
$o+h$, with cone weights $a_i'$, act while the joints move with the flex $v$. The edges
contribute nothing, because they keep their lengths to first order. The cone bars, which
now end at $o+h$, leave only the term $h\cdot\sum_ia_i'v_i$, which must therefore vanish.
So $\sum_ia_i'v_i$ is orthogonal to the line through $o$ and $o+h$, and in the limit the
same holds for $\sum_ia_iv_i$. In case (ii) the stress and the flex exchange roles. If
the defect is nonzero, then neither the stress nor the flex can follow the cone point in
the direction of the defect.

In particular, \eqref{orth} holds as soon as the stress or the flex extends
continuously to all nearby cone points. This has three consequences. The
Wachspress stress extends, because the volumes that define it vary
continuously, and this proves the weak conjecture (Corollary~\ref{weak}). Near
a generic cone point every stress extends, so for each fixed polytope the
strong conjecture holds at almost every cone point (Corollary~\ref{generic}).
Finally, for an interior cone point in dimension three every flex extends,
which is how we prove Theorem~\ref{main}(a) in Section~\ref{three}.

This helps to explain why experiments supported the conjecture. Apart from the hypercube
in $\R^4$, the examples described in \cite[Section~5]{CGTW} are in dimension three, where
it holds for every convex polytope and every interior cone point.

For exterior cone points and tori, the conjecture already fails in dimension three.

\begin{theorem}\label{outside}
\textup{(a)} For every $d\ge3$ there are a convex $d$-polytope with $d+2$
vertices and a cone point outside it for which some stress is not orthogonal to
some flex. No $d$-polytope with fewer vertices has this property.

\textup{(b)} There are a torus embedded in $\R^3$, with nine vertices and nine
planar faces, and a cone point outside all its face planes for which some
stress is not orthogonal to some flex.
\end{theorem}

For polyhedral spheres in $\R^3$, convex or not, \eqref{orth} can fail only if some face
plane contains the cone point (Theorem~\ref{sphere}). This is the case in (a) for $d=3$,
but not in (b).

\head{Related work}
Theorem~\ref{principle} has a generic counterpart. For frameworks in which all joints
are generic, \eqref{orth} was observed by Dewar \cite[Remark~6.2]{PPW}. By continuity
it extends to limits of a stress and a flex along a common sequence of such
frameworks (compare \cite[Section~6.2]{PPW}). In Theorem~\ref{principle} only the cone
point moves, and only one of the two has to be a limit.

For spheres, the lifting construction of Section~\ref{three} is classical. If no face plane contains the cone point, it can be deduced after
projection from the cone point \cite[Theorem~3.6]{SW} from Crapo and Whiteley
\cite[Theorem~5.1(ii), Corollary~5.2 and Remark~5.7]{CW94}, who also announce that
it fails for toroidal polyhedra. Folkerts \cite[Section~4]{Folkerts} proves
\eqref{orth} for the Wachspress stress of a convex $3$-polytope, obtained from the
Hessian of the polar volume, by a closely related argument with rotations attached
to the edges. Cycle conditions for liftings go back to
\cite[Corollary~3.2 and Theorem~3.3]{Whiteley}, and
\cite[Examples~3.6 and~4.10]{CW93} shows how they fail on toroidal graphs.

\head{Formal verification}
Theorems~\ref{main}(b), \ref{principle} and~\ref{outside}(a) have been checked in
Lean~4. The final statement describes the scope of this check and the use of AI
agents.

\section{The counterexample}\label{example}

\subsection{A stress from two affine relations}

An \emph{affine relation} between points $r_1,\dots,r_m$ is a vector
$\alpha\in\R^m$ with $\sum_i\alpha_i=0$ and $\sum_i\alpha_ir_i=0$.

\begin{lemma}\label{product}
If $\alpha$ and $\beta$ are affine relations between $r_1,\dots,r_m$, the
weights $\omega_{ij}=\alpha_i\beta_j+\alpha_j\beta_i$ are in equilibrium at
every point, that is, $\sum_j\omega_{ij}(r_j-r_i)=0$ for all $i$.
\end{lemma}
\begin{proof}
The sum equals
$\alpha_i\sum_j\beta_j(r_j-r_i)+\beta_i\sum_j\alpha_j(r_j-r_i)$, and both sums
vanish.
\end{proof}

If $\alpha$ and $\beta$ have disjoint supports, only pairs between the two supports
carry weight.

\subsection{Eight vertices in dimension four}\label{eight}

Let $J(x,y)=(-y,x)$ be the quarter turn of the plane, let $q_1=(1,0)$,
$q_2=(0,1)$, $q_3=(-1,-1)$, and take
\[
 x_{i\pm}=(q_i,\pm1,0)\quad(i=1,2,3),\qquad
 y_\pm=(0,0,\tfrac12,\pm1),\qquad o=(0,0,\tfrac12,0).
\]
The points $x_{i\pm}$ are the vertices of a triangular prism in the hyperplane
$\{x_4=0\}$. The segment between the poles $y_\pm$ crosses this hyperplane at
its midpoint $o$, which lies inside the prism. Hence the convex hull $P$ of the
eight points is a bipyramid over the prism. Its edges are the nine edges of the
prism and the twelve segments that join a pole to a vertex of the prism, and
$o$ is an interior point of $P$. (Instead of $\frac12$, any number strictly between $-1$ and $1$ would do.)

\head{The flex}
Only the upper triangle twists, as the top square does for the coned cube in
\cite[Figure~1]{PPW}. Put $v_{i+}=(Jq_i,0,0)$ and let all other
velocities be zero. The three edges of the triangle keep their lengths to
first order because the triangle moves rigidly. Every other bar at $x_{i+}$
ends at $x_{i-}$, at a pole or at $o$. Its projection to the first two
coordinates vanishes or is parallel to $q_i$, and $q_i\cdot Jq_i=0$, which
proves \eqref{flex}.

This is where the fourth dimension enters. The rotation fixes every point of the plane
$\{x_1=x_2=0\}$, which is not contained in the hyperplane of the prism. The poles lie in
this plane on either side of the prism. So each of them is joined to all six vertices and
still keeps its distances from the turning triangle.

\head{The stress}
The vertices $x_{1\pm},x_{2\pm}$ of the prism form a parallelogram, and $o$ is
the midpoint of the poles:
\[
 x_{1+}-x_{1-}-x_{2+}+x_{2-}=0,\qquad y_++y_--2o=0 .
\]
These are affine relations with disjoint supports. By Lemma~\ref{product} they
yield a stress carried by the segments between
$\{x_{1\pm},x_{2\pm}\}$ and $\{y_+,y_-,o\}$, all of which are bars. The bars
from $x_{1+}$ and $x_{2-}$ to the poles have weight $1$, those from $x_{1-}$
and $x_{2+}$ have weight $-1$. The cone weights are
\[
 a_{1+}=a_{2-}=-2,\qquad a_{1-}=a_{2+}=2 .
\]

\head{The defect}
Among the four vertices with nonzero cone weight, only $x_{1+}$ and $x_{2+}$
move. Therefore
\[
 \sum_i a_iv_i=-2v_{1+}+2v_{2+}=-2\bigl(J(q_1-q_2),0,0\bigr)=(-2,-2,0,0)\ne0 .
\]
This disproves the strong conjecture in dimension four, even for interior cone points.

\subsection{Every dimension at least four}

Let $k=d-3\ge1$ and write $\R^d=\R^2\times\R\times\R^k$. We replace the two poles by the vertices of a
$k$-simplex. Let $s_0,\dots,s_k\in\R^k$ be the vertices of a simplex with
barycentre $0$, and put
\[
 x_{i\pm}=(q_i,\pm1,0),\qquad y_j=(0,\tfrac12,s_j)\quad(0\le j\le k),\qquad
 o=(0,\tfrac12,0).
\]
The prism and the simplex span complementary affine subspaces that meet in
$o$, and $o$ lies in the relative interior of both. Translate $o$ to the
origin. A linear functional is at most one on $P=\conv\{x_{i\pm},y_j\}$ exactly
when it is at most one on the prism and on the simplex, and its restrictions to
the two subspaces can be prescribed independently. Therefore the proper
faces of $P$
are the convex hulls of a proper face of the prism and a proper face of the
simplex, one of which may be empty. In particular $o$ is an interior point,
$P$ has $6+(k+1)=d+4$ vertices, and its edges are the edges of the prism, all
segments between the prism and the simplex and, if $k\ge2$, the edges of the
simplex.

The twist of the upper triangle is again a flex, by the same argument. The
relations
\[
 x_{1+}-x_{1-}-x_{2+}+x_{2-}=0,\qquad
 \tfrac{2}{k+1}(y_0+\dots+y_k)-2o=0
\]
give a stress by Lemma~\ref{product}, again carried by bars. Its cone weights
are the same as before, and the defect is $(-2,-2,0,\dots,0)$. This proves
Theorem~\ref{main}(b).\hfill\qedsymbol

\section{Moving the cone point}\label{moving}

The proof of Theorem~\ref{principle} rests on an identity that compares a flex
and a stress for two different cone points.

\begin{lemma}\label{displacement}
Let $v$ be a flex for the cone point $o$ and $(\omega',a')$ a stress for the
cone point $o'$, with the same joints and edges. Then
\begin{equation}\label{finite}
 (o'-o)\cdot\sum_i a'_iv_i=0 .
\end{equation}
\end{lemma}
\begin{proof}
Multiply the edge equations in \eqref{flex} by $\omega'_{ij}$, add them up and
collect the terms at each joint. By \eqref{balance} for $o'$,
\[
 0=\sum_{ij\in E}\omega'_{ij}(p_j-p_i)\cdot(v_j-v_i)
  =-\sum_i v_i\cdot\sum_j\omega'_{ij}(p_j-p_i)
  =-\sum_i a'_i(p_i-o')\cdot v_i .
\]
Since $(p_i-o)\cdot v_i=0$, we may replace $p_i-o'$ by $o-o'$.
\end{proof}

This is the principle of virtual work \cite[Lemma~3.8]{Izmestiev17}, applied with two
different cone points. The same identity results from \cite[(8)]{Folkerts} if the origin is
placed at $o'$.  For the Wachspress stress,
energies that involve two cone points are used in \cite[Lemma~6.1]{Energies} and
\cite[Section~2.3]{GTW}.

\begin{proof}[Proof of Theorem~\ref{principle}]
Fix a line through $o$ with direction $h$. In case (i), apply \eqref{finite} to $v$ and to
stresses for cone points $o'\ne o$ on this line whose cone weights $a'$ tend to $a$. As
$o'-o$ is a nonzero multiple of $h$, we get $h\cdot\sum_ia'_iv_i=0$ and in the limit
$h\cdot\sum_ia_iv_i=0$. In case (ii), apply it in the same way to the given stress and to
flexes for cone points on the line that tend to $v$. The line is arbitrary.
\end{proof}

\begin{corollary}[Weak conjecture, {\cite[Theorem~1.2]{PPW}}]\label{weak}
For a convex polytope and an interior cone point, the Wachspress stress is
orthogonal to every flex.
\end{corollary}
\begin{proof}
Let $F_i(o)$ be the facet dual to $p_i$ of the polar polytope
$\{x:(p_i-o)\cdot x\le1\text{ for all }i\}$. The Wachspress stress has the cone
weights $a_i(o)=\vol_{d-1}(F_i(o))/\|p_i-o\|$ \cite[Section~3]{PPW}. While $o$
moves in the interior of $P$, the polar keeps its combinatorial type, and its
vertices move continuously, since the vertex dual to a facet
$P\cap\{x:u\cdot x=c\}$ is $u/(c-u\cdot o)$. Hence the $a_i(o)$ are
continuous (see
also \cite[Remark~3.7]{Winter24}) and Theorem~\ref{principle}(i) applies.
\end{proof}

In \cite{PPW} the weak conjecture is deduced from a vector-valued Schl\"afli
formula \cite[Theorem~1.11]{SS}, and Winter \cite[Section~3.3]{Winter26} reduces it to an application of
the divergence theorem. Apart from the equilibrium of the Wachspress weights
\cite[Lemma~3.2]{PPW}, the argument above uses only that the volumes vary
continuously.

For a cone point $o$, let $R(o)$ be the matrix of the linear system
\eqref{flex} in the unknowns $v_1,\dots,v_n$. Its left kernel consists of the
stresses.

\begin{corollary}\label{generic}
Fix the joints $p_1,\dots,p_n\in\R^d$ and the edges. If $\rank R(o)$ is the
largest rank that occurs for any cone point, then every stress is orthogonal
to every flex. All other cone points lie in a proper algebraic subset of
$\R^d$.
\end{corollary}
\begin{proof}
If the rank is maximal at $o$, some minor of that size is nonzero at $o$ and
hence at all nearby cone points. By Cramer's rule every stress at $o$ then
extends to stresses that depend continuously on the cone point, and
Theorem~\ref{principle}(i) applies. All other cone points are common zeros of
the minors of this size, which are polynomials in $o$ and do not all vanish
identically.
\end{proof}

\section{Dimension three}\label{three}

In dimension two Theorem~\ref{main}(a) is elementary. Put $o=0$. Then
$v_i=t_iJp_i$ for some $t_i\in\R$, and the equation of an edge $ij$ becomes
$(t_j-t_i)\,p_i\cdot Jp_j=0$. Since the line through $p_i$ and $p_j$ misses the
interior point $0$, all $t_i$ agree and the flex is trivial.

In dimension three we treat polyhedral spheres, which need not be convex. A
\emph{polyhedral sphere} is a finite regular cell decomposition of the two-sphere,
so that every face is bounded by a simple closed path and every edge lies in two
distinct faces, together with a point
$p_i\in\R^3$ for each vertex, such that the endpoints of an edge are distinct
and the vertices of each face lie in a plane. We fix such a plane for each
face. Faces are allowed to intersect.

Put $o=0$. By Theorem~\ref{principle}(ii) it suffices to extend every flex to all nearby
cone points. We look for angular velocities that work for all of them at once. A
\emph{parallel lift} of a flex $v$ is a family of vectors
$U_i\in\R^3$ with
\begin{equation}\label{lift}
 v_i=U_i\times p_i\quad\text{for every }i,\qquad
 U_j-U_i\in\R(p_j-p_i)\quad\text{for every edge }ij .
\end{equation}

For $p_i\ne0$ the velocity $v_i$ determines $U_i$ up to a multiple of $p_i$. The proof of
Theorem~\ref{sphere} uses this freedom to satisfy the condition on every edge.

\begin{lemma}\label{extend}
A flex with a parallel lift is orthogonal to every stress.
\end{lemma}
\begin{proof}
For $b\in\R^3$ put $v_i(b)=U_i\times(p_i-b)$. If $U_j-U_i=\mu(p_j-p_i)$, then
\[
 v_j(b)-v_i(b)=U_i\times(p_j-p_i)+\mu(p_j-p_i)\times(p_j-b)
\]
is orthogonal to $p_j-p_i$. This makes $v(b)$ a flex for the cone point $b$. It
depends continuously on $b$, and $v(0)=v$. Apply
Theorem~\ref{principle}(ii).
\end{proof}

\begin{theorem}\label{sphere}
If no face plane of a polyhedral sphere contains the cone point, then every flex has
a parallel lift, and every stress is orthogonal to every flex.
\end{theorem}

No facet plane of a convex polytope contains an interior point, so this contains
Theorem~\ref{main}(a) for $d=3$.

\begin{proof}
Put $o=0$, and let $v$ be a flex. Every edge $ij$ lies in a face whose plane misses
$0$, so $p_i$ and $p_j$ are linearly independent. Since $p_i\cdot v_i=0$, we can write
$v_i=u_i\times p_i$. The equation of the edge reads
$p_i\cdot v_j+p_j\cdot v_i=0$, that is,
\[
 (u_i-u_j)\cdot(p_i\times p_j)=0 .
\]
Hence $u_i-u_j$ is a combination of $p_i$ and $p_j$. Choose a linear functional
$\ell$ with $\ell(p_i)=\ell(p_j)=1$ and put
\begin{equation}\label{delta}
 \delta_{ij}=\ell(u_i-u_j).
\end{equation}
This is the sum of the two coefficients, so it does not depend on the choice
of $\ell$.

The plane of a face $f$ has an equation $\ell_f=1$, and $\ell_f$ may be used in
\eqref{delta} for all edges of $f$. Hence the numbers $\delta_{ij}$ add up to zero
around every face. On a sphere, every closed
path of edges is a combination of boundaries of faces. Consequently there are
numbers $c_i$ with $\delta_{ij}=c_j-c_i$ for all edges.

Put $U_i=u_i+c_ip_i$. Then $U_i\times p_i=v_i$. For an edge $ij$, the vector
$U_i-U_j$ is a combination of $p_i$ and $p_j$ with
$\ell(U_i-U_j)=\delta_{ij}+c_i-c_j=0$, hence a multiple of $p_i-p_j$. This shows that
$(U_i)$ is a parallel lift, and Lemma~\ref{extend} completes the proof.
\end{proof}

The sphere enters only through the fact that boundaries of faces generate all cycles.
On a surface of higher genus the remaining cycles can obstruct lifting even if no face
plane contains the cone point. Section~\ref{outsideproof} makes use of this.

\section{At most \texorpdfstring{$d+3$}{d+3} vertices}\label{small}

We prove Theorem~\ref{minimum} by induction on $d$, which takes care of pyramids. If $P$
is not a pyramid, we show more: the coned framework has only trivial flexes. To first
order, a nontrivial flex changes the distance between some vertices that are not joined
by an edge. Every affine relation between the joints gives, by Lemma~\ref{product},
forces in equilibrium. These do no work, which imposes linear conditions on the changes,
and with at most $d+3$ vertices the conditions force them to vanish. Nothing later
depends on this section.

\subsection{Pyramids}

The property that every stress is orthogonal to every flex is invariant under
invertible affine maps. If $L$ is linear and invertible, replacing $p_i$ and $o$ by $Lp_i$
and $Lo$ does not change the stresses, and $(v_i)$ is a flex before the change
exactly when $(L^{-\mathsf T}v_i)$ is one afterwards.

Let $P$ be a pyramid with top vertex $p_n$. In suitable affine coordinates of
$\R^d=\R^{d-1}\times\R$ we have
\[
 o=0,\qquad p_n=(0,s)\ \text{ with }s>0,\qquad p_i=(r_i,-1)\quad(i<n).
\]
The line through $p_n$ and $o$ meets the base in its relative interior, so $0$
is an interior point of $Q=\conv\{r_1,\dots,r_{n-1}\}\subset\R^{d-1}$.

Let $v$ be a flex. After subtracting a trivial flex we may assume that
$v_n=0$. For $i<n$ the bars from $p_i$ to $o$ and to $p_n$ show that $v_i$ is
orthogonal to $p_i$ and to $p_n$. Hence $v_i=(v_i',0)$ with $r_i\cdot v_i'=0$, and
$v'$ is a flex of the framework of $Q$ coned from $0$. Let $(\omega,a)$ be a
stress, and let $\eta_i$ be its weight on the edge $p_ip_n$. The two components
of \eqref{balance} at $p_i$ are
\[
 (s+1)\eta_i=-a_i,\qquad
 \sum_{j<n}\omega_{ij}(r_j-r_i)=(a_i+\eta_i)\,r_i=\frac{s}{s+1}\,a_i\,r_i .
\]
The restriction of $\omega$ to the edges of $Q$ is therefore a stress of the coned
framework of $Q$, with cone weights proportional to the $a_i$. The polytope $Q$
has dimension $d-1$ and at most $(d-1)+3$ vertices. By induction, or by
Theorem~\ref{main}(a) if $d-1=3$, we get $\sum_{i<n}a_iv_i'=0$, and therefore
$\sum_ia_iv_i=0$.

\subsection{Gale diagrams}\label{gale}

Now suppose that $P$ is not a pyramid. Then $P$ is not a simplex, so
$n=d+1+m$ with $m=1$ or $m=2$. The affine relations between $p_1,\dots,p_n$
form a vector space of dimension $m$. Choose a basis, and let $g_i\in\R^m$
consist of the $i$-th entries of the basis vectors. The affine relations are
then the vectors $(\ell(g_i))_i$, where $\ell$ runs through the linear
functionals on $\R^m$. The family $(g_i)$ is a \emph{Gale diagram} of $P$. In this section an open
half-space is a set $\{\ell>0\}$ with a nonzero linear functional $\ell$, so its
boundary contains $0$. We
need three standard facts (see \cite[Sections~5.4 and~6.3]{Grunbaum}) and include
their proofs.

\begin{enumerate}
\item[(G1)] \emph{All $g_i$ are nonzero.} If $g_i=0$, then $p_i$ occurs in no
affine relation and lies outside the affine hull of the other vertices, which
makes $P$ a pyramid.
\item[(G2)] \emph{Every open half-space $\{\ell>0\}$ contains at least two of
the $g_i$, counted with multiplicity.} Otherwise some nontrivial affine
relation has at most one positive entry, and a vertex would be a convex
combination of the others.
\item[(G3)] \emph{If $p_ip_j$ is not an edge of $P$, some open half-space
contains $g_i$ and $g_j$ and no other $g_l$.} The segment $p_ip_j$ is an edge
exactly when some affine function vanishes at $p_i$ and $p_j$ and is positive
at all other vertices. The vectors of values of affine functions at the
vertices are the $x\in\R^n$ with $\sum_lx_lg_l=0$. If $p_ip_j$ is not an edge, there are
therefore no positive numbers $x_l$ with $\sum_{l\ne i,j}x_lg_l=0$. By
separation there is a linear functional $\ell\neq0$ with $\ell(g_l)\le0$ for
all $l\ne i,j$. By (G2) the half-space $\{\ell>0\}$ then contains $g_i$ and
$g_j$.
\end{enumerate}

\noindent
We call $\{i,j\}$ \emph{isolated} if an open half-space contains $g_i$ and
$g_j$ and no other $g_l$.

Since $o$ is an interior point, there are $\lambda_i>0$ with $\sum_i\lambda_i=1$ and
$\sum_i\lambda_ip_i=o$. Put $w_i=\lambda_i^{-1}g_i$. The same pairs are isolated for the
$w_i$ as for the $g_i$.

\begin{lemma}\label{strain}
If the coned framework of $P$ has a nontrivial flex, there are numbers $\kappa_{ij}$, one
for each isolated pair and not all zero, such that
\begin{equation}\label{star}
 \sum_{\{i,j\}}\kappa_{ij}\,\alpha(w_i)\,\alpha(w_j)=0
 \qquad\text{for every affine function }\alpha\colon\R^m\to\R .
\end{equation}
\end{lemma}
\begin{proof}
Let $v$ be the flex, and put $\kappa_{ij}=\lambda_i\lambda_j(p_j-p_i)\cdot(v_j-v_i)$ for
all pairs. This is zero if $p_ip_j$ is an edge and hence, by (G3), if $\{i,j\}$ is not
isolated. If all $\kappa_{ij}$ were zero, $v$ would preserve all distances between the
joints to first order. As the joints affinely span $\R^d$, it would be trivial.

Write $\alpha=t+\ell$ with $t\in\R$ and $\ell$ linear. The numbers
$\rho_i=\lambda_i\alpha(w_i)=\lambda_it+\ell(g_i)$ at $p_i$ and $\rho_o=-t$ at $o$ form an
affine relation between the $n+1$ joints. By Lemma~\ref{product} the products of these
numbers are weights in equilibrium at every joint, if all pairs of joints are regarded as
bars. Such forces do no work, that is,
\[
 0=\sum_{i<j}\rho_i\rho_j\,(p_j-p_i)\cdot(v_j-v_i)+\sum_i\rho_i\rho_o\,(p_i-o)\cdot v_i
  =\sum_{i<j}\kappa_{ij}\,\alpha(w_i)\,\alpha(w_j),
\]
because $(p_i-o)\cdot v_i=0$.
\end{proof}

It remains to show that \eqref{star} forces all $\kappa_{ij}$ to vanish. For $m=1$ an
isolated pair consists of all $w_i$ of one sign, and a function $\alpha$ that vanishes
exactly at a vector of the other sign shows that its coefficient is zero. For $m=2$ we
have $n=d+3\ge7$, and we use the following lemma.

\subsection{Isolated pairs in the plane}

\begin{lemma}\label{planar}
Let $n\ge7$, and let $w_1,\dots,w_n\in\R^2$ be nonzero vectors, not necessarily
distinct. If numbers $\kappa_{ij}$, one for each isolated pair, satisfy \eqref{star} with
$m=2$, then all of them are zero.
\end{lemma}

\begin{proof}
Suppose that the set $M$ of all isolated pairs with $\kappa_{ij}\ne0$ is not empty.
We say that a line \emph{meets} the pair $\{i,j\}$ if it contains $w_i$ or $w_j$. If
$\alpha$ vanishes exactly on a given line, only the pairs that this line does not meet
contribute to \eqref{star}. Therefore
\begin{equation}\label{line}
 \text{no line meets all but one of the pairs in $M$.}
\end{equation}
In all cases but one we shall find a line that contradicts this.

\head{Two distant pairs}
Number the vectors cyclically by direction, and let $\gamma_i\ge0$ be the angle from
$w_i$ to $w_{i+1}$, so that $\sum_i\gamma_i=2\pi$. The vectors in an open half-plane are
consecutive. An isolated pair therefore has the form $\{i,i+1\}$, and
$\gamma_{i-1}+\gamma_i+\gamma_{i+1}\ge\pi$, because $w_{i-1}$ and $w_{i+2}$ lie outside
the half-plane.

Suppose that an index $k$ belongs to all pairs of $M$ except one, say $\{i,j\}$. An open
half-plane contains $w_i$ and $w_j$ but not $w_k$. So $w_k$ differs from both, and some
line through $w_k$ contains neither of them, which contradicts \eqref{line}. Since no
index belongs to three isolated pairs, it follows that $M$ has at least four elements or
consists of three pairwise disjoint pairs.

Hence $M$ contains two pairs $\{i,i+1\}$ and $\{j,j+1\}$ such that $i$ and $j$ have
cyclic distance at least three. Otherwise fix $i$ with $\{i,i+1\}\in M$. The other
indices with this property differ from it by at most two, and no two of them differ by
three or four, because $n\ge7$. So all pairs of $M$ are among
$\{l,l+1\},\{l+1,l+2\},\{l+2,l+3\}$ for some $l$, which we have just excluded.

\begin{figure}[b]
\centering
\newcommand{\points}[1]{\foreach \p/\pos/\l in {#1}{\fill[black!80] (\p) circle (1.5pt);
 \node[\pos=1.5pt] at (\p) {$\l$};}\fill[black!55] (0,0) circle (1pt);}
\begin{tikzpicture}[scale=1.22,line cap=round,font=\small]
 \fill[ink,opacity=.10] (0,-1.62) rectangle (2.35,1.62);
 \draw[black!45] (-2.35,0)--(2.35,0) (0,-1.62)--(0,1.62);
 \draw[warm,line width=1pt] (-1.9,1.3)--(.6,-1.2);
 \points{{-1.5,.9}/left/A,{0,1.3}/left/B,{-1.95,0}/below/N,{1.05,0}/below/R,{1.75,0}/below/R',{0,-1.3}/left/C,{0,-.6}/left/D}
\end{tikzpicture}\hspace{12mm}%
\begin{tikzpicture}[scale=1.22,line cap=round,font=\small]
 \fill[ink,opacity=.10] (-2.35,-1.62) rectangle (0,1.62);
 \draw[black!45] (-2.35,0)--(2.35,0) (0,-1.62)--(0,1.62);
 \draw[black!60,dash pattern=on 3pt off 2.4pt] (1.1,-1.05)--(.5,1.3)--(.2,-1.3);
 \draw[warm,line width=1pt] (-2.31,-.195)--(.95,1.544);
 \points{{-1.35,1.0}/above/A,{.5,1.3}/{below right}/B,{-1.95,0}/below/N,{1.25,0}/{above right}/R,{1.8,0}/{above right}/R',{1.1,-1.05}/right/C,{.2,-1.3}/right/D}
\end{tikzpicture}
\caption{The two lines at the end of the proof of Lemma~\ref{planar}. Left: the shaded
half-plane isolates $\{R,R'\}$, and the line $AD$ contains neither $R$ nor $R'$. Right:
the shaded half-plane isolates $\{N,A\}$. The lines $BC$ and $BD$ do not contain $N$, so
the line $BN$ contains neither $C$ nor $D$.}
\label{figlines}
\end{figure}

\head{The axis}
Let $\{A,B\}$ and $\{C,D\}$ be these two pairs, where the letters also denote the
vectors. The sums $\gamma_{i-1}+\gamma_i+\gamma_{i+1}$ and
$\gamma_{j-1}+\gamma_j+\gamma_{j+1}$ are at least $\pi$ and have no angle in common. So
both are equal to $\pi$, and all other angles vanish. Hence the remaining $n-4\ge3$
vectors lie on a line through $0$, which we call the \emph{axis}, with at least one of
them on each side of $0$. The half-planes that isolate $\{A,B\}$ and $\{C,D\}$ contain
none of these vectors, so they are the two open sides of the axis. Hence $A,B$ lie on
one side and $C,D$ on the other.

Any other isolated pair contains a vector on the axis, since $A$ and $B$ are separated
from $C$ and $D$ in the cyclic order. An open half-plane contains with a vector all
vectors of the same direction. The pair is therefore either formed by all vectors on one
half-axis, or \emph{mixed}, that is, formed by the only vector on a half-axis and one of its two
neighbours.

\emph{No mixed pair in $M$.} Let $h$ be a linear function that vanishes on the axis and is
positive at $A$ and $B$, hence negative at $C$ and $D$. For $\alpha=1+sh$ the pairs on
the axis contribute constants to \eqref{star}. The coefficients of $s$ and $s^2$ give
\[
 \kappa_{AB}\bigl(h(A)+h(B)\bigr)+\kappa_{CD}\bigl(h(C)+h(D)\bigr)=0,\qquad
 \kappa_{AB}\,h(A)h(B)+\kappa_{CD}\,h(C)h(D)=0 .
\]
The first equation shows that $\kappa_{AB}$ and $\kappa_{CD}$ have the same sign, the
second that they have opposite signs, a contradiction.

\emph{A mixed pair in $M$} (Figure~\ref{figlines}). As there are at least three vectors on
the axis, all mixed pairs contain the same vector $N$ on the axis. Its neighbours are one
of $A,B$ and one of $C,D$, and we choose the names such that they are $A$ and $D$. Now all
pairs of $M$ contain $A$ or $D$, except possibly the
pair $\{R,R'\}$ of all vectors on the half-axis opposite to $N$. Suppose that
$\{R,R'\}\in M$. An open half-plane contains $R$ and $R'$ but neither $A$ nor $D$, and
hence no point of the segment $AD$. The line $AD$ crosses the axis in a point of this
segment, so it contains neither $R$ nor $R'$, but it meets all other pairs of $M$. This
contradicts \eqref{line}.

So every pair of $M$ except $\{A,B\}$ and $\{C,D\}$ contains $N$, and by symmetry we may
assume that $\{N,A\}\in M$. An open half-plane contains $N$ but none of $B,C,D$. By the
same argument the lines $BC$ and $BD$ do not contain $N$. Hence the line $BN$ contains
neither $C$ nor $D$, but it meets all pairs of $M$ other than $\{C,D\}$. This
contradicts \eqref{line} again.
\end{proof}

This completes the proof of Theorem~\ref{minimum}.\hfill\qedsymbol

\section{Exterior cone points and tori}\label{outsideproof}

Both parts of Theorem~\ref{outside} use the same stress. Let three joints
$A,B,C$, any two of which are joined by an edge, form a parallelogram with the
cone point,
\begin{equation}\label{parallelogram}
 A+C=B+o .
\end{equation}
Lemma~\ref{product} with $\alpha=\beta=(1,-1,1,-1)$ gives twice the pairwise products
of these numbers. The products themselves are therefore a stress on the six bars
between $A,B,C$ and $o$. Its cone
weights are $-1,1,-1$ at $A,B,C$. If a flex moves exactly one of these three joints,
then \eqref{orth} fails.

\begin{figure}[b]
\centering
\begin{tikzpicture}[scale=1.12,line join=round,line cap=round,
  x={(0.94cm,-0.24cm)},y={(0.62cm,0.42cm)},z={(0cm,1.18cm)}]
 \coordinate (A) at (1,1,0);\coordinate (B) at (1,-1,0);
 \coordinate (Aa) at (-1,1,0);\coordinate (Bb) at (-1,-1,0);
 \coordinate (N) at (0,0,1);\coordinate (O) at (0,2,1);
 \draw[black!50,line width=.5pt] (A)--(Aa)--(Bb) (Aa)--(N);
 \draw[black!75,line width=.6pt] (B)--(Bb)--(N);
 \fill[ink,opacity=.10] (A)--(B)--(N)--(O)--cycle;
 \draw[ink,line width=1.1pt] (A)--(B)--(N)--(O)--cycle (A)--(N) (B)--(O);
 \draw[warm,line width=1pt,-{Stealth[length=5pt]}] (A)--++(0.5,0,0.5);
 \draw[warm,line width=1pt,-{Stealth[length=5pt]}] (Aa)--++(0.5,0,-0.5);
 \foreach \p in {A,Aa}\fill[warm] (\p) circle (1.6pt);
 \foreach \p in {B,Bb,N}\fill[black!80] (\p) circle (1.5pt);
 \fill[ink] (O) circle (1.8pt);
 \node[below right=-1pt,font=\small] at (A) {$A$};
 \node[below=1pt,font=\small] at (B) {$B$};
 \node[above left=-1pt,font=\small] at (Aa) {$A'$};
 \node[left=1pt,font=\small] at (Bb) {$B'$};
 \node[above left=-1pt,font=\small] at (N) {$C$};
 \node[above right=-1pt,font=\small,ink] at (O) {$o$};
\end{tikzpicture}\hspace{14mm}%
\begin{tikzpicture}[scale=1.05,line join=round,line cap=round,
  x={(0.92cm,-0.44cm)},y={(0.56cm,0.62cm)},z={(0cm,1.02cm)}]
 \foreach \n/\s/\h in {A/1/-1,B/2/0,C/1/1}{
  \coordinate (\n1) at (\s,0,\h);\coordinate (\n2) at (0,\s,\h);
  \coordinate (\n3) at (-\s,-\s,\h);}
 \coordinate (O) at (0,0,0);
 \foreach \n in {A,C}\draw[black!50,line width=.5pt] (\n1)--(\n2)--(\n3)--cycle;
 \foreach \i in {2,3}\draw[black!50,line width=.5pt] (A\i)--(B\i)--(C\i)--cycle;
 \draw[warm,line width=.9pt] (B1)--(B2)--(B3)--cycle;
 \fill[ink,opacity=.10] (A1)--(B1)--(C1)--(O)--cycle;
 \draw[ink,line width=1.1pt] (A1)--(B1)--(C1)--(O)--cycle (A1)--(C1) (B1)--(O);
 \draw[warm,line width=1pt,-{Stealth[length=5pt]}] (B1)--++(0,0.8,0);
 \draw[warm,line width=1pt,-{Stealth[length=5pt]}] (B2)--++(-0.8,0,0);
 \draw[warm,line width=1pt,-{Stealth[length=5pt]}] (B3)--++(0.8,-0.8,0);
 \foreach \i in {1,2,3}{\fill[warm] (B\i) circle (1.6pt);
  \fill[black!80] (A\i) circle (1.4pt) (C\i) circle (1.4pt);}
 \fill[ink] (O) circle (1.8pt);
 \node[below=1pt,font=\small] at (A1) {$A_1$};
 \node[below right=-1pt,font=\small] at (B1) {$B_1$};
 \node[above=2.5pt,xshift=3pt,font=\footnotesize,fill=white,inner sep=.7pt] at (C1) {$C_1$};
 \node[left=2pt,font=\small,ink] at (O) {$o$};
\end{tikzpicture}
\caption{Two failures in $\R^3$. In both cases three joints form a parallelogram
with the cone point $o$ (shaded), all of its sides and diagonals are bars, and
exactly one of the three joints moves. Left: a square pyramid with an exterior
cone point. Right: an embedded torus with nine quadrilateral faces, whose middle
ring turns. The other cone bars are not drawn.}
\label{figthree}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{outside}(a)]
A $d$-polytope with at most $d+1$ vertices is a simplex. For every cone point, all pairs
of joints are then joined by bars, so every flex is trivial and \eqref{orth} holds.

For $d=3$ take the pyramid over a square (Figure~\ref{figthree}) with
\[
 A=(1,1,0),\quad A'=(-1,1,0),\quad B=(1,-1,0),\quad B'=(-1,-1,0),\quad
 C=(0,0,1)
\]
and the exterior cone point $o=(0,2,1)$. Then \eqref{parallelogram} holds. The
facet planes $ABC$ and $A'B'C$ contain $o$. The bars from $A$ to $B$, $C$ and $o$
are therefore coplanar, and $A$ may move along their normal $(1,0,1)$. Likewise $A'$ may move
along $(1,0,-1)$. The edge $AA'$ keeps its length to first order, because both
velocities have the same component along it. With the other vertices at rest this is a flex, and among $A,B,C$
only $A$ moves. The defect is $(-1,0,-1)$.

For larger $d$ form iterated pyramids. Suppose that $P\subset\R^{d}$ has $d+2$
vertices and that \eqref{orth} fails for the cone point $0\notin P$. In $\R^{d+1}$ take the pyramid
over $P\times\{0\}$ with top vertex $(0,1)$. Let the new vertex be at rest and
give all new bars weight zero. The new length equations hold because
$p_i\cdot v_i=0$. The defect is unchanged. The cone point is still exterior,
since $P\times\{0\}$ is the intersection of the pyramid with the hyperplane
$\R^d\times\{0\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{outside}(b)]
Let $q_1,q_2,q_3$ be as in Section~\ref{eight}, let $o=0$, and put
\[
 A_j=(q_j,-1),\qquad B_j=(2q_j,0),\qquad C_j=(q_j,1)\qquad(j=1,2,3).
\]
Let $T$ be the triangle with vertices $q_j$, and $K$ the triangle with vertices
$(1,-1)$, $(2,0)$, $(1,1)$ in the half-plane $\{(r,z):r>0\}$. The surface
\[
 \{(ru,z):u\in\partial T,\ (r,z)\in\partial K\}
\]
is an embedded torus, because $0$ is interior to $T$ and so $(ru,z)$ determines
$u$ and $r$. A side of $T$ on the line $\ell(u)=1$ and a side of $K$ give a
planar trapezoid, which lies in the plane $\ell(x,y)=1$ or
$\ell(x,y)\pm z=2$. None of these planes contains $o$. The nine trapezoids are
the faces of the torus. Its edges form the three rings $A_1A_2A_3$, $B_1B_2B_3$,
$C_1C_2C_3$ and the three meridians $A_jB_jC_j$.

Let the middle ring turn, with velocity $(Jq_j,0)$ at $B_j$, and let the other
six vertices be at rest. The bars $B_iB_j$ keep their lengths to first order
because the ring rotates. The other bars at $B_j$ project to multiples of $q_j$
in the first two coordinates. So this is a flex. Finally $A_1+C_1=B_1+o$, the
three joints $A_1,B_1,C_1$ are pairwise joined by edges, and only $B_1$ moves.
The defect is $(Jq_1,0)=(0,1,0)$.
\end{proof}

The meridian $A_1B_1C_1$, which bounds no face, is one of the additional cycles
mentioned at the end of Section~\ref{three}.

\section*{Statement on AI use and verification}

The author set up and directed the AI agents that produced the arguments, the text, the
literature search and the Lean code. The agents used the models GPT-6.3 Astra Max (OpenAI)
and Claude Opus 5.6 Max (Anthropic). Apart from the results
verified in Lean~4, listed below, the proofs have been checked only by AI agents. The
author has rerun the Lean verification.

The Lean~4 files that accompany this paper are available at
\href{https://github.com/fstepho/stress-flex-lean/tree/v1.0.0}{github.com/fstepho/stress-flex-lean},
version 1.0.0, under the Apache License 2.0. They prove Theorem~\ref{main}(b) for the
polytopes of Section~\ref{example}, with one choice of the simplex in each
dimension, including the lists of their vertices and edges and the fact that the
cone point is interior. They also prove Theorem~\ref{principle}, the first statement of
Corollary~\ref{generic}, Lemma~\ref{planar} (by a different argument),
Theorem~\ref{outside}(a), and the equations of all bars of the torus. The orthogonality in Theorem~\ref{sphere} is derived from
explicit hypotheses: Euler's formula,
connectedness of the graph and of the dual graph, two distinct faces at every edge,
the cycle condition for oriented
face boundaries, and the stated conditions on the positions.  The main
steps proved only in the text are the passage from a convex polytope or a
polyhedral sphere to these hypotheses, the embedding of the torus, the second statement of
Corollary~\ref{generic}, Corollary~\ref{weak} and, apart from Lemma~\ref{planar},
the proof of Theorem~\ref{minimum}.

\begingroup\small\raggedright

\endgroup
\end{document}